\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=26mm]{geometry}
\usepackage[hidelinks,pdftitle={A Dirichlet Airy Crossover for Driven Continuum-Edge Absorption},pdfauthor={Lin Tao}]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\ii}{\mathrm i}
\newcommand{\Ai}{\operatorname{Ai}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\title{A Dirichlet Airy Crossover for Driven\\ Continuum-Edge Absorption}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\ \small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}\\ \small \texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study a forced scalar phase-mixing envelope on a finite interval, with an exactly linear continuum frequency, spatial Dirichlet conditions, and smooth driving equal to one near the lower edge. As the diffusion tends to zero, the absorption has a universal edge-detuning profile. We prove convergence of the full rescaled derivative energy, locally uniformly in detuning, by comparison with an explicit half-line Airy solution and control of both cutoff-commutator terms. The limiting absorption outside the continuum is asymptotic to $1/(\sqrt{2}|q|^{3/2})$, while well inside it tends to $\pi$. At the edge itself the exact value is $\pi/6$, one sixth of the interior normalization; neglecting the homogeneous Dirichlet correction instead gives $\pi/2$. The theorem concerns the stipulated driven scalar boundary problem, not a damping rate or a complete magnetohydrodynamic model.
\end{abstract}

\section{The exact forced problem}

Driven continuum absorption and phase mixing are closely related but a local response in the continuum interior need not satisfy the spatial boundary conditions at its edge. In the standing-wave analysis of Heyvaerts and Priest \cite{hp}, the cubic phase-mixing admittance already arises in the forced second-order wave problem. The question here is instead how the real absorption changes when the resonance approaches a \emph{Dirichlet spatial endpoint} on precisely its diffusive scale. The exact model is stipulated directly, rather than obtained by a uniform approximation of a full magnetohydrodynamic system.

Fix $s>0$, a real base frequency $\omega_0$, and a real $f\in C^\infty[0,1]$ equal to one on a fixed neighborhood $[0,\rho]$ of the left endpoint ($\rho>0$) and zero near the right endpoint. No sign condition on $f$ away from the edge is needed. With diffusion $\eta>0$, let
\begin{equation}
\partial_t b+\ii(\omega_0+sx)b=\eta b_{xx}+f(x)e^{-\ii\omega t},
\qquad b(0,t)=b(1,t)=0.
\label{evol}
\end{equation}
The stationary response $b=u(x)e^{-\ii\omega t}$ to detuning $\delta=\omega-\omega_0$ satisfies
\begin{equation}
-\eta u''+\ii(sx-\delta)u=f,\qquad u\in H^1_0(0,1).
\label{finite}
\end{equation}
The complex form of \eqref{finite} is bounded on $H^1_0(0,1)$, with real part $\eta\norm{u'}_2^2$ on the diagonal. Poincar\'e's inequality gives coercivity, hence existence and uniqueness by the complex form theorem. Local elliptic regularity gives the ordinary differential equation with its boundary values. The absorption, normalized for the complex envelope without an additional real-field averaging factor, is
\begin{equation}
D_\eta(\delta):=\operatorname{Re}\int_0^1 \bar f u\,dx
                =\eta\int_0^1|u'|^2\,dx.
\label{energy}
\end{equation}
The equality follows by testing \eqref{finite} against $\bar u$ and taking real parts.

Define the diffusion length $h=(\eta/s)^{1/3}$, and set $\delta=shq$, where $q\in\mathbb R$ is the scaled signed detuning. Let
\begin{equation}
\mathcal L_q=-\partial_y^2+\ii(y-q).
\label{L}
\end{equation}

\begin{theorem}\label{mainthm}
For each $q\in\mathbb R$ there is a unique $U_q\in H^1_0(0,\infty)$ satisfying
\begin{equation}
\mathcal L_q U_q=1
\label{half}
\end{equation}
in local distributions. Put $F_D(q)=\int_0^\infty |U_q'|^2\,dy$. Then $F_D$ is finite, continuous and strictly positive. For every compact real $q$-set $K$ and all sufficiently small $h>0$,
\begin{equation}
\sup_{q\in K}|sD_\eta(shq)-F_D(q)|\le C_Kh^{3/2}.
\label{uniformlimit}
\end{equation}
In fact, the zero extension of $sh u(hy)$ converges in $H^1(0,\infty)$ to $U_q$, with $L^2$ error $O_K(h^{1/2})$ and derivative error $O_K(h^{3/2})$.
The limiting profile has the exact and sharp asymptotic normalizations
\begin{equation}
\boxed{\displaystyle
 F_D(-Q)\sim\frac{1}{\sqrt2\,Q^{3/2}},\qquad
 F_D(0)=\frac{\pi}{6},\qquad
 F_D(Q)\longrightarrow\pi\quad(Q\to+\infty).}
\label{normalizations}
\end{equation}
\end{theorem}
Here $H^1_0(0,\infty)$ imposes the zero trace at $y=0$. The constant right-hand side is not an $L^2$ vector, and $yU_q$ need not be in $L^2(0,\infty)$. In particular, the half-line equation is not an $L^2$ resolvent applied to a constant vector. The detuning limits in \eqref{normalizations} are limits of the profile obtained in \eqref{uniformlimit}; they do not assert joint uniformity for arbitrarily moving $q=q(h)$.

\section{The particular solution and the Dirichlet correction}

Introduce the full-line function
\begin{equation}
 V(z)=\int_0^\infty e^{-t^3/3-\ii zt}\,dt,\qquad z\in\mathbb R.
\label{V}
\end{equation}
All moments of $e^{-t^3/3}$ are integrable, so the integral is differentiable to every order in $z$. For $g(t,z)=e^{-t^3/3-\ii zt}$, the identity $-\partial_tg=(t^2+\ii z)g$ gives
\begin{equation}
 -V''(z)+\ii zV(z)=-\int_0^\infty\partial_tg(t,z)\,dt=1.
\label{Vode}
\end{equation}
This fixes the imaginary sign in \eqref{half}. The function \eqref{V} is also $\pi\operatorname{Hi}(-\ii z)$, where $\operatorname{Hi}$ is the Scorer function \cite[Eq.~9.12.20]{dlmf}.

Writing $k(t)=e^{-t^3/3}$, the values $k(0)=1$ and $k'(0)=k''(0)=0$, together with integrability of $k^{(4)}$, give by four integrations by parts
\begin{equation}
 V(z)=\frac{1}{\ii z}+O(|z|^{-4}),\qquad
 V'(z)=O(|z|^{-2})\quad (|z|\to\infty).
\label{Vtail}
\end{equation}
The derivative estimate follows by integrating the transform of $tk(t)$ twice. The estimates hold on both real tails. Thus $V,V'\in L^2(\mathbb R)$ and $\operatorname{Re}V\in L^1(\mathbb R)$. In the Fourier convention of \eqref{V}, Plancherel's identity gives
\begin{equation}
 \int_{\mathbb R}|V'(z)|^2\,dz
    =2\pi\int_0^\infty t^2 e^{-2t^3/3}\,dt=\pi.
\label{bulk}
\end{equation}
The last integral equals $1/2$ by substituting $2t^3/3$.

For the homogeneous boundary correction, let $c=e^{\ii\pi/6}$ and
$A_q(y)=\Ai(c(y-q))$. Since $c^3=\ii$, the Airy differential equation gives $\mathcal L_q A_q=0$. The large-$y$ decay of $A_q$ and $A_q'$ follows from the Airy asymptotic expansions \cite[Eqs.~9.7.5--6]{dlmf}: the argument $c(y-q)$ approaches the positive ray of angle $\pi/6$ in the decay sector. The denominator $A_q(0)$ is nonzero for every real $q$. If it vanished, integrating the homogeneous equation against $\bar A_q$ on $[0,Y]$ and taking real parts would give, on sending $Y\to\infty$,
$\int_0^\infty |A_q'|^2=0$. Here the homogeneous zero boundary term at $0$ and the exponential decay at infinity are decisive. This contradicts the nontrivial Airy solution.

It follows that the normalized decaying homogeneous solution and the desired inhomogeneous solution are
\begin{equation}
 H_q(y)=\frac{\Ai(c(y-q))}{\Ai(-cq)},\qquad
 U_q(y)=V(y-q)-V(-q)H_q(y).
\label{U}
\end{equation}
They have $H_q(0)=1$ and $U_q(0)=0$. Equations \eqref{Vode} and \eqref{U} prove \eqref{half}, while \eqref{Vtail} and Airy decay show that $U_q\in H^1_0(0,\infty)$ with leading algebraic tail $1/[\ii(y-q)]$.

To prove uniqueness without a weighted-domain assumption, let $v\in H^1_0(0,\infty)$ be the difference of two distributional solutions. It is locally $H^2$ since $v''=\ii(y-q)v$ in distributions. Choose a smooth cutoff $\chi_Y$ equal to one on $[0,Y]$, zero beyond $2Y$, and satisfying $|\chi_Y'|\le C/Y$. Testing $\mathcal L_q v=0$ against $\chi_Y^2\bar v$ (or by compactly supported $H^1$ approximation with zero trace) gives the real identity
\begin{equation}
 \int_0^\infty\chi_Y^2|v'|^2
   =-2\operatorname{Re}\int_0^\infty\chi_Y\chi_Y'v'\bar v.
\label{unique}
\end{equation}
The imaginary multiplication vanishes on taking real parts. The right side tends to zero, bounded by $CY^{-1}\norm{v'}_2\norm v_2$. Hence $v'=0$, and the zero trace or square integrability gives $v=0$.

For compact $K$, the continuous nonzero Airy denominator in \eqref{U} has a positive minimum modulus. Combining the two tails with continuity on bounded $y$-intervals yields
\begin{equation}
 |U_q(y)|\le \frac{C_K}{1+y},\qquad
 |U_q'(y)|\le\frac{C_K}{(1+y)^2},\qquad q\in K,\ y\ge0.
\label{compacttail}
\end{equation}
These estimates imply continuity of $q\mapsto U_q$ in $H^1$ by dominated convergence. Therefore $F_D$ is continuous and finite. It is strictly positive: zero derivative energy would force $U_q=0$, contrary to \eqref{half}.

\section{Global energy convergence from the finite interval}

Set $R=1/h$ and $w_{h,q}(y)=sh u(hy)$ for $0<y<R$. Since $\eta=sh^3$, the exact rescaling of \eqref{finite} and \eqref{energy} gives
\begin{equation}
 \mathcal L_q w_{h,q}=f(hy),\quad
 w_{h,q}(0)=w_{h,q}(R)=0,\qquad
 sD_\eta(shq)=\int_0^R|w_{h,q}'(y)|^2\,dy.
\label{scaled}
\end{equation}
The factor on the derivative energy follows from $u'(hy)=w_{h,q}'(y)/(sh^2)$ and $dx=h\,dy$.

To control the entire interval rather than just compact subintervals, compare with $Z_{h,q}(y)=f(hy)U_q(y)$. It satisfies both exact endpoint conditions in \eqref{scaled}. Its defect is only a cutoff commutator:
\begin{equation}
 r_{h,q}:=\mathcal L_q Z_{h,q}-f(hy)
    =-2h f'(hy)U_q'(y)-h^2 f''(hy)U_q(y).
\label{comm}
\end{equation}
The derivatives of $f$ vanish for $hy\le\rho$, so the terms in \eqref{comm} are supported in the region $y\ge\rho/h$. From \eqref{compacttail},
\begin{align}
 \norm{r_{h,q}}_{L^2(0,R)}
 &\le C_K\left[
 h\left(\int_{\rho/h}^\infty(1+y)^{-4}\,dy\right)^{1/2}
 +h^2\left(\int_{\rho/h}^\infty(1+y)^{-2}\,dy\right)^{1/2}
 \right]\notag\\
 &\le C_K h^{5/2}.
\label{residual}
\end{align}
No derivative errors from the unobserved right tail or a second endpoint layer have been ignored, since $Z_{h,q}(R)=0$ exactly.

For $e=w_{h,q}-Z_{h,q}$ on $(0,R)$, use $\mathcal L_q e=-r_{h,q}$ and the real energy identity:
\begin{equation}
 \norm{e'}_2^2
 \le\norm{r_{h,q}}_2\norm e_2
 \le \frac{R}{\pi}\norm{r_{h,q}}_2\norm{e'}_2 .
\label{esterror}
\end{equation}
The last term uses the interval Dirichlet Poincar\'e inequality. Thus $\norm{e'}_2\le C_Kh^{3/2}$ and $\norm e_2\le C_Kh^{1/2}$. These estimates do not require a uniform inverse bound for a non-self-adjoint Airy operator on a growing interval.

Extend $w_{h,q}$, $Z_{h,q}$ and $e$ by zero to the whole half-line. These are valid $H^1_0$ extensions by the two Dirichlet traces. Continuing $f$ by zero beyond one, the difference $Z_{h,q}-U_q=(f(hy)-1)U_q$ vanishes for $y\le\rho/h$. Using \eqref{compacttail} again gives
\begin{align}
 \norm{Z_{h,q}-U_q}_2&\le C_Kh^{1/2},\
 \norm{(Z_{h,q}-U_q)'}_2&\le C_K(h^{3/2}+h\,h^{1/2})
     \le C_Kh^{3/2}.
\end{align}
Together with \eqref{esterror} this establishes the claimed full $H^1$ convergence and rates. Since the derivative norms of $U_q$ are uniformly bounded on $K$, the difference of the squared derivative norms is $O_K(h^{3/2})$ as well. The exact energy identity \eqref{scaled} then proves \eqref{uniformlimit}. In particular the profile depends only on the specified driving value at the edge, not its shape away from the edge.

\section{The three limiting normalizations}

\subsection*{Exterior and interior detuning}
The homogeneous correction in \eqref{U} satisfies an exact boundary energy identity. Integrate its homogeneous equation against $\bar H_q$, taking real parts on $[0,Y]$ and passing to infinity using Airy decay. As $H_q(0)=1$,
\begin{equation}
 \norm{H_q'}_2^2=-\operatorname{Re}H_q'(0)
 =-\operatorname{Re}\left[c\frac{\Ai'(-cq)}{\Ai(-cq)}\right].
\label{Hnorm}
\end{equation}
The sign is therefore fixed by positivity of the derivative norm. On the exterior and interior detuning rays $q=-Q$ and $q=Q$, respectively, with $Q>0$, the principal arguments of $-cq$ are $\pi/6$ and $-5\pi/6$. On either fixed ray the standard Airy expansion \cite[Eqs.~9.7.5--6]{dlmf} gives
\[
 \frac{\Ai'(z)}{\Ai(z)}=-z^{1/2}(1+O(|z|^{-3/2})).
\]
These principal square roots, multiplied by $c$, have angles $+\pi/4$ and $-\pi/4$ respectively. In particular the second ray is not the excluded negative real Airy ray. Equation \eqref{Hnorm} becomes
\begin{equation}
 \norm{H_{\pm Q}'}_2^2=\frac{\sqrt Q}{\sqrt2}\,[1+O(Q^{-3/2})].
\label{Hlarge}
\end{equation}
It is unnecessary to integrate the potentially large unnormalized Airy function through its complex growth sector. By \eqref{Vtail}, $|V(\pm Q)|^2=Q^{-2}[1+O(Q^{-3})]$. Hence the derivative energy of the correction in \eqref{U} is
\begin{equation}
 |V(\mp Q)|^2\norm{H_{\pm Q}'}_2^2
       =\frac{Q^{-3/2}}{\sqrt2}[1+O(Q^{-3/2})].
\label{boundarylarge}
\end{equation}

For $q=-Q$, the particular derivative is restricted to $z=y+Q\ge Q$, so its squared norm is $O(\int_Q^\infty z^{-4}dz)=O(Q^{-3})$. Its norm is $O(Q^{-3/2})$, negligible compared with the homogeneous correction norm of order $Q^{-3/4}$. The triangle and reverse triangle inequalities therefore give
\begin{equation}
 F_D(-Q)=\frac{Q^{-3/2}}{\sqrt2}[1+O(Q^{-3/4})].
\label{outside}
\end{equation}
For $q=Q$, the particular derivative on $z\ge-Q$ has squared norm $\pi+O(Q^{-3})$ by \eqref{bulk}, whereas the correction norm tends to zero by \eqref{boundarylarge}. Thus
\begin{equation}
 F_D(Q)=\pi+O(Q^{-3/4}).
\label{inside}
\end{equation}
These are successive detuning limits of the exact profile.

As a direct verification of the mechanism in \eqref{outside}, one can instead use a boundary-layer trial independent of the Airy logarithmic derivative. Let $a(y)=1/[\ii(y+Q)]$, $\lambda=e^{\ii\pi/4}\sqrt Q$, and $W=a-a(0)e^{-\lambda y}$. It satisfies the exact Dirichlet condition, and
\[
 \mathcal L_{-Q}W-1=-a''-\ii a(0)y e^{-\lambda y}.
\]
The two squared residual norms are $4/(5Q^5)$ and $1/(\sqrt2 Q^{7/2})$ respectively, by direct integration. Thus the residual norm is $O(Q^{-7/4})$. The difference $d=U_{-Q}-W$ has $d,d'\in L^2$ and $(y+Q)d\in L^2$ from the improved tail remainder in \eqref{Vtail}. The imaginary and real parts of the energy identity, justified first with cutoffs as in \eqref{unique}, give
\[
 Q\norm d_2^2\le\norm{\mathcal L_{-Q}d}_2\norm d_2,\qquad
 \norm{d'}_2^2\le\norm{\mathcal L_{-Q}d}_2\norm d_2 .
\]
Consequently $\norm{d'}_2=O(Q^{-9/4})$. The exponential layer of $W$ has derivative energy exactly $1/(\sqrt2 Q^{3/2})$, while $\norm{a'}_2^2=1/(3Q^3)$. This recovers the leading coefficient in \eqref{outside} and locates it at the forced boundary.

\subsection*{The exact value at the edge}
For any real $q$, integrate \eqref{half} against $\bar U_q$, first on $[0,Y]$, and let $Y\to\infty$ using \eqref{Vtail} and Airy decay. One obtains
\begin{equation}
 F_D(q)=\int_0^\infty\operatorname{Re} U_q(y)\,dy.
\label{realint}
\end{equation}
Only the real part is asserted integrable; the complex forcing integral may have a logarithmically divergent imaginary part. The boundary terms vanish since $U_q(0)=0$ and $U_q,U_q'$ decay algebraically or faster.

At $q=0$, insert the factor $e^{-\varepsilon y}$ into the real particular contribution of \eqref{V} for $\varepsilon>0$. Absolute convergence justifies exchanging the integrals:
\begin{align*}
 \int_0^\infty e^{-\varepsilon y}\operatorname{Re}V(y)\,dy
  &=\int_0^\infty e^{-t^3/3}\frac{\varepsilon}{\varepsilon^2+t^2}\,dt\\
  &=\int_0^\infty \frac{e^{-\varepsilon^3 v^3/3}}{1+v^2}\,dv
    \longrightarrow \frac{\pi}{2}.
\end{align*}
Dominated convergence applies both to this last integral and to removing the real Abel cutoff by \eqref{Vtail}. The coefficient of the homogeneous correction in \eqref{U} satisfies
\[
 \frac{V(0)}{\Ai(0)}=\Gamma(1/3)\Gamma(2/3)=\frac{2\pi}{\sqrt3}.
\]
Here $V(0)=3^{-2/3}\Gamma(1/3)$ by substitution, and
$\Ai(0)=3^{-2/3}/\Gamma(2/3)$ by \cite[Eq.~9.2.3]{dlmf}. Since the Airy function is entire and decreases uniformly in the complex sector from angles zero to $\pi/6$, the arc integral on a large circle tends to zero. Rotation of the integration path and the standard positive-real Airy integral \cite[Eq.~9.10.11]{dlmf} then give
\[
 \int_0^\infty\Ai(cy)\,dy=c^{-1}\int_0^\infty\Ai(v)\,dv
     =\frac{e^{-\ii\pi/6}}{3}.
\]
By \eqref{U} and \eqref{realint} the real correction is exactly $\pi/3$ and
\[
 F_D(0)=\frac{\pi}{2}-\frac{2\pi}{\sqrt3}
                  \frac{\cos(\pi/6)}{3}=\frac{\pi}{6}.
\]
This completes Theorem~\ref{mainthm}. The exact Dirichlet correction is essential at the edge: simply taking half the full-line particular integral would give $\pi/2$ rather than the required $\pi/6$.

\paragraph{Reproducibility.} The accompanying standalone mathematical blocks of the two original diagnostics are provided as \texttt{anc/check\_exact\_math.py} and \texttt{anc/check\_r02\_math.py} (Python 3 and SymPy). Private-source provenance checks are omitted; no claim of public replay of the private original archive is made. The analytic proof above is independent of these checks.
\section{Relation to prior work and scope}

Heyvaerts and Priest \cite[Sec.~IV, Eqs.~(45)--(46), (49)--(50), (52)--(57), (61)--(65)]{hp} already obtain driven standing-wave response with a cubic integral and Scorer derivative after their phase-mixing approximation. The full-line normalization in \eqref{bulk} is consistent with their squared-derivative integral: $V(z)=\pi\operatorname{Hi}(-\ii z)$ and $|V'(z)|^2$ is even, so the positive-half-line Scorer integral in their Eq.~(65) equals $1/(2\pi)$. The theorem above makes no novelty claim for that cubic admittance, the cube-root scaling, or the bulk response. It isolates the exact scalar \emph{Dirichlet endpoint} correction together with its controlled finite-domain limit.

Li et al.~\cite[Secs.~1, 3, 4.1 and 5]{li} consider a coupled continuum with neighboring crossings near a toroidicity-induced gap. Their isolated-crossing absorption is inversely proportional to slope, qualitatively consistent with the bulk $\pi/s$ here. Their gap-tip regimes, however, involve two coupled poloidal components and different matching; neither those regimes nor uniform reduction of the magnetohydrodynamic equations to \eqref{evol} follows from our proof.

The conclusions are restricted to the exact prescribed scalar linear envelope, single linear crossing, fixed Dirichlet interval and driving, and compact-detuning limit followed by profile asymptotics. No monotonicity or global extremum of $F_D$, uniform moving-detuning assertion, other boundary condition, unforced mode-damping theorem, coupled field dynamics, or stellar stability inference is made.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research, proof checking and manuscript preparation.

\end{document}